\documentclass[11pt]{article}
\usepackage[letterpaper,hmargin=1.02in,vmargin=.94in]{geometry}
\usepackage{amsmath,amssymb,amsthm,booktabs,xcolor,microtype}
\definecolor{ink}{HTML}{125667}
\usepackage[colorlinks=true,allcolors=ink]{hyperref}
\hypersetup{pdftitle={Spectral Compression, Lattice Chains and Slope Obstructions},pdfauthor={Zhongpai Gao}}
\allowdisplaybreaks
\newtheorem{thm}{Theorem}

\newtheorem{prop}[thm]{Proposition}
\newtheorem{cor}[thm]{Corollary}
\newcommand{\Z}{\mathbb Z}
\newcommand{\Q}{\mathbb Q}
\newcommand{\R}{\mathbb R}
\newcommand{\HH}{\mathcal H}
\newcommand{\II}{\mathcal I}
\newcommand{\rk}{\operatorname{rank}}
\newcommand{\dist}{\operatorname{dist}}
\newcommand{\diag}{\operatorname{diag}}
\newcommand{\hb}{H_{\rm bin}}
\newcommand{\pos}[1]{\left(#1\right)_{\!+}}

\title{\vspace{-1.7em}Spectral Compression, Lattice Chains\\and Slope Obstructions}
\author{Zhongpai Gao}
\date{24 December 2026}
\begin{document}
\maketitle
\begin{abstract}
A sum can be small because its terms cancel. How much of that
cancellation survives when we bound every sublattice at once?
For a table of congruences we compute both the least possible rank
and the cost of such a bound. At rank $3n$ for $n$ rows that change
sign, one prescribed projection retains a signed sum. The uniform
bound replaces the terms by their absolute values. For a Hecke
character of $\Q(\sqrt 2)$, keeping the resulting excess bounded
is equivalent to the Riemann hypothesis for that character.
Sections~\ref{sec:graph}--\ref{sec:window} give this argument
independently of the initial bounds on quotient heights.
We also study a lattice with $N$ rows indexed by products of two primes.
Even if one mixes different rows and chooses a different reduction
prime on each, prescribing planes up to $o(N)$ lost dimensions
costs at least a constant times $N$ in log covolume at rank
$2N+o(N)$. Explicit planes attain this order.
\end{abstract}

\paragraph{What survives compression?}
For two numbers \(1\) and \(-1\) the signed sum is zero, whereas
the sum of absolute values is two. Sections~\ref{sec:graph}
and~\ref{sec:uniform} show exactly where this change occurs when
a bound must hold for every sublattice. Start there for the
arithmetic test. The first four sections address a different
question about a single matrix. They separate the effect of
divisibility from that of a gap in rank. The Gaussian example in
Section~\ref{sec:gaussian} is the only use of a symmetric-power
zero theorem.

\section{A height bound from one flattening}\label{sec:height}

Group the indices of a tensor into row and column indices. This
gives a matrix, called a flattening, without changing the sum of the
squared entries. We compare two quantities visible in this matrix,
the common divisor of its largest nonzero minors and its distance
from a space of lower rank.

Let $\Lambda=\bigotimes_{i=1}^s\Z^{n_i}$ with its standard orthonormal
basis. Let $T\in\Lambda$ be nonzero and let $L$ be a rational linear
subspace of $\Lambda_{\Q}$. Suppose that a partition of the sites into
two groups gives a matrix of rank $R$ for $T$, whereas every element
of $L$ has rank at most $a<R$ in the same flattening. Write
\[
 \tau=\frac aR,\qquad D=\dist(T,L_{\R}),\qquad
 z=1-\frac{D^2}{\|T\|_F^2}.
\]
Here $\|\cdot\|_F$ denotes the Frobenius norm. Since $\Lambda\cap L$
is saturated, the image of $T$ in the free quotient
$\Lambda/(\Lambda\cap L)$ therefore has a unique expression $g u$,
where $u$ is primitive and $g$ is a positive integer.

Let $d_R$ be the positive greatest common divisor of the minors
of order $R$ of the flattening of $T$. For $0\le t,z<1$ define the one-sided
relative entropy by
\[
 \II_t(z)=
 \begin{cases}
 t\log(t/z)+(1-t)\log((1-t)/(1-z)),&z>t,\\
 0,&z\le t .
 \end{cases}
\]
All logarithms are natural. Terms with zero weight are taken by continuity.

\begin{thm}\label{th:height}
The number $c=d_R/g^{R-a}$ is a positive integer, and
\begin{equation}\label{eq:height}
 (1-\tau)\log g+\frac{\log c}{R}+\frac12\II_\tau(z)
 \ \le\ \log\frac{\|T\|_F}{\sqrt R}.
\end{equation}
\end{thm}

The rank correction also occurs for tensor lines in
\cite[Proposition~4.2]{BC}. The first two terms sum to
$(\log d_R)/R$. The factor $c$ measures what is left after removing
the divisibility forced by the quotient. In the quotient metric the shortest real
lift of $u$ has length $D/g$. Thus the degree of the line $\Z u$ is
\begin{equation}\label{eq:degree}
 \alpha=-\log\|u\|=\log(g/D).
\end{equation}
Even when every invariant factor is a unit, the distance $D$ can be
arbitrarily small (Section~\ref{sec:lift}).

\begin{proof}[Proof of Theorem~\ref{th:height}]
Choose an integral lift $C$ of $u$. Then $T=B+gC$ for some
$B\in\Lambda\cap L$. Expand any minor of order $R$ by multilinearity
in its columns. A term using more than $a$ columns of $B$ vanishes.
Hence $g^{R-a}\mid d_R$. At least one such minor is nonzero.
If $\sigma_1\ge\cdots\ge\sigma_R>0$ are the nonzero singular values,
the squared Frobenius norm of the $R$th exterior power gives
\begin{equation}\label{eq:minors}
 c^2g^{2(R-a)}=d_R^2
 \ \le\ \sum_{|I|=|J|=R}|\det T_{I,J}|^2
 =\prod_{i=1}^{R}\sigma_i^2 .
\end{equation}

All minors of size $a+1$ vanish as polynomials in the coordinates
of a rational basis of $L$. Thus the rank bound holds on $L_{\R}$.
For $B'\in L_{\R}$ with $n$ columns, choose $n-a$ orthonormal vectors in its
kernel. On these vectors $T-B'$
agrees with $T$. The sum of their squared image lengths is at least
the sum of the smallest $n-a$ eigenvalues of $T^{\mathsf t}T$. Hence
\[
 \sum_{i>a}\sigma_i^2\le D^2,\qquad
 v=\frac{\sum_{i\le a}\sigma_i^2}{\|T\|_F^2}\ge z .
\]
For $0<a<R$, apply the arithmetic--geometric mean inequality to each
of the two groups of squared singular values:
\[
 \prod_i\sigma_i^2\le
 \left(\frac{\|T\|_F^2}{R}\right)^R
 \left(\frac v\tau\right)^a
 \left(\frac{1-v}{1-\tau}\right)^{R-a}.
\]
The logarithmic derivative of the last two factors together is
$R(\tau-v)/(v(1-v))$. Their maximum subject to $v\ge z$ is
$\exp(-R\II_\tau(z))$. Taking logarithms in \eqref{eq:minors} proves
\eqref{eq:height}. For $a=0$ we have $L=0$ and $z=0$, and a single
arithmetic--geometric mean inequality suffices.
\end{proof}

\paragraph{How much is lost in the bound?}
Let $h$ count the nonzero minors of order $R$. One may add
$\log(h)/(2R)$ to the left of \eqref{eq:height}. In fact put
$p_i=\sigma_i^2/\|T\|_F^2$ and $u_i=1/R$. Then
\[
 \log\frac{\|T\|_F}{\sqrt R}
 =\frac{\log d_R}{R}
 +\frac1{2R}\log\!\sum_{|I|=|J|=R}
       \left|\frac{\det T_{I,J}}{d_R}\right|^2
 +\frac12\sum_{i=1}^R u_i\log\frac{u_i}{p_i}.
\]
This follows by taking logs of the exterior power identity. The
sum inside the logarithm is at least $h$ by integrality. The last
term measures the uneven distribution of squared singular values.
The two-group argument just given bounds it below by
$\II_\tau(z)/2$.

Thus for $0<a<R$ equality in the original bound requires and
suffices that exactly one such minor be nonzero, the singular values
be constant within each group, and $v=\max(z,\tau)$. For $a=0$
there is a single group. In the strengthened bound replace the
minor condition by the requirement that every nonzero minor of
order $R$ have magnitude $d_R$.

\section{Spectral gaps on product subspaces}\label{sec:gap}

Let $E_i$ be finite-dimensional rational vector spaces and
$F_i\subset E_i$ subspaces of dimensions $a_i>0$. Set
$L=\bigotimes_i F_i$. For a nonzero tensor $T\in\bigotimes_i E_i$
let $r_i$ be the rank of the flattening at site $i$ against the
remaining sites, and put $b_i=\min(a_i,r_i)$.

We use an evaluation $\HH$ that is finite on nonzero tensors,
additive under tensor products grouped at the same sites, and
nonincreasing under rational linear maps acting separately at each
site. Set $\HH(0)=-\infty$ and suppose that for some width $W>0$
the following folding inequality holds:
\[
 e^{\HH(\sum_j Z_j)/W}\le\sum_j e^{\HH(Z_j)/W}.
\]
We require the same width on all tensor powers. For example,
$\HH$ may be log matrix rank with $W=1$. The gap measures the
drop in this value when we restrict the available coordinates.

\begin{prop}\label{prop:gap}
If $\HH(Z)\le\HH(T)-\Delta$ for all $Z\in L$, then
\begin{equation}\label{eq:gap}
 \frac{\Delta}{W}\le\sum_{i=1}^s\log(r_i/b_i).
\end{equation}
\end{prop}

\begin{proof}
At site $i$ choose a basis adapted to the image of the map from the
dual of the remaining sites to $E_i$ defined by $T$. In these bases,
$T$ uses only $r_i$ coordinates at each site. The basis changes
here serve only to compute spectral values. All heights use the
original orthonormal bases.

At site $i$ of $T^{\otimes n}$, choose $b_i$ of the $r_i$ coordinates
uniformly and independently in each copy. Their Cartesian product
is a box. A given coordinate string belongs to a random box with
probability $(b_i/r_i)^n$. Choose the number of independent boxes to be
\[
 N_i=\left\lceil(1+n\log r_i)(r_i/b_i)^n\right\rceil .
\]
The expected number of uncovered strings is at
most $r_i^n\exp(-N_i(b_i/r_i)^n)\le e^{-1}$. Fix a cover and assign
each string to the first box containing it.

The resulting disjoint coordinate projections at each site expand
$T^{\otimes n}$ into at most $\prod_i N_i$ terms. Each projection
first restricts to a full box and then to the strings assigned to
that box. The first step produces a product of $n$ tensors, each
supported on at most $b_i$ coordinates at every site $i$. Invertible
maps can move each such tensor into $L$. The second step still acts
separately at each site because the assignments were made site by
site. Each term has value at most $n(\HH(T)-\Delta)$. Folding gives
$n\Delta/W\le\sum_i\log N_i$. Divide by $n$ and let $n$ tend to infinity.
\end{proof}

\subsection{Comparison with the relative height inequality}

For $\Delta>0$ let $\rho\in(0,1)$ satisfy
\[
 \frac{\hb(\rho)}{\rho}=\frac{\Delta}{W},\qquad
 \hb(t)=-t\log t-(1-t)\log(1-t).
\]
The derivative of $\hb(t)/t$ is $\log(1-t)/t^2<0$, and the ratio
decreases from infinity to zero.

\begin{cor}\label{cor:height}
In the integral setting of Theorem~\ref{th:height}, suppose a
flattening satisfies $\tau\le\rho$. Then
\begin{equation}\label{eq:compare}
 (1-\rho)\log g+\tfrac12\II_\rho(z)
 \le\log\|T\|_F-\tfrac12\log R.
\end{equation}
\end{cor}

\begin{proof}
For $t<z$ the derivative of $\II_t(z)$ is
$\log(t(1-z)/(z(1-t)))<0$. For $t\ge z$ the function vanishes.
Use $g,c\ge1$ in \eqref{eq:height}.
\end{proof}

Under the hypotheses of Le Blanc's relative height theorem
\cite[Theorem~B.2]{LB}, \eqref{eq:compare} implies its strong
inequality in the case without labels. The correction
$\tfrac12\log R$ comes from retaining the sum of the squares
in each group of singular values.

\subsection{Choosing a group of sites}\label{sec:group}

For a nonempty proper subset $S$ of the sites let $R_S$ be the rank
of $T$ across $S$ and its complement. The largest rank achieved by
an element of $L$ across this cut is
\[
 a_S=\min\left\{\prod_{i\in S}a_i,\prod_{i\notin S}a_i\right\}.
\]
Indeed, pairing $a_S$ basis vectors on each side attains this rank.
By \eqref{eq:gap} and $\hb(t)/t>-\log t$, we have
$\rho>\prod_i(b_i/r_i)$. Thus a sufficient condition for
Corollary~\ref{cor:height} is
\begin{equation}\label{eq:cut}
 \frac{a_S}{R_S}\le\prod_i\frac{b_i}{r_i}.
\end{equation}
If exactly one site satisfies $a_i<r_i$, take that site alone.
When several do, grouping them can give a strictly stronger test.

\paragraph{Simultaneous equality.}
Let all four spaces be $\Q^4$. Restrict the first two to the line
spanned by $e_1$ and leave the other two unrestricted. Set
\[
 T=\sum_{i,j=1}^4 d_{ij}\,e_i\otimes e_j\otimes e_i\otimes e_j,\qquad
 d_{11}=3,\qquad d_{ij}=2\quad ((i,j)\ne(1,1)).
\]
Take $\HH$ to be the logarithm of the rank across $\{1,2\}$ and
$\{3,4\}$, with $W=1$. The rank is multiplicative on tensor products
and subadditive on sums. We have $\HH(T)=\log16$ and $\HH(Z)=0$
for nonzero $Z\in L$. Since $r_i=4$ at every site, the gap
$\Delta=\log16$ attains \eqref{eq:gap}.
\begin{center}
\begin{tabular}{lcccc}
\toprule
Sites in $S$ & $R_S$ & $a_S$ & $a_S/R_S$ & $a_S/R_S\le\rho$\\
\midrule
$\{1\}$ or $\{2\}$ &4&1&$1/4$& No\\
$\{1,2\}$ &16&1&$1/16$& Yes\\
\bottomrule
\end{tabular}
\end{center}
Indeed, $4\hb(1/4)=\log4+3\log(4/3)<\log16$ and
$16\hb(1/16)>\log16$. Hence $1/16<\rho<1/4$.
The grouped matrix has $g=2$, $D^2=60$, $\|T\|_F^2=69$ and $z=9/69$.
The only maximal minor is the determinant $3\cdot 2^{15}$, so $c=3$. The two groups of
singular values consist of a single $3$ and fifteen copies of $2$.
Here $v=z>1/16$ in the proof of Theorem~\ref{th:height}, and
\eqref{eq:height} also holds with equality.

\section{Lattice chains and local costs}\label{sec:chains}

\subsection{Recovering the endpoint map}

Consider a chain of finite free integral lattices
$E_b\xrightarrow{d_b}\cdots\xrightarrow{d_1}E_0$.
For a single prime $p$, the construction of
\cite[Theorem~10.4]{LB} gives a fully faithful realization of
chains of fixed length. On the graded lattice the normalized
lowering operator $D_p=N_{p,1}/(-c_p)$ acts by
$D_p|_{E_j}=j\,d_j$, where $c_p$ is the local constant of that
construction. A morphism of one-step chains is a commutative square.
For integral matrices $A,B$ and $T'=BTA^{\mathsf t}$ the pair of
squares is
\[
 T\ \longleftarrow\ TA^{\mathsf t}\ \longrightarrow\ BTA^{\mathsf t}.
\]
The left arrow uses $A^{\mathsf t}$ on the source and the right
arrow uses $B$ on the target. An arbitrary restriction need not give
a forward morphism from $T$ to $T'$.

\begin{prop}\label{prop:divided}
For two chains of lengths $b,c$, take the ordinary tensor product
of \cite[Section~9]{LB}, with
$D_{\rm tot}=D_p\otimes1+1\otimes D'_p$. On the top summand one has
\begin{equation}\label{eq:divided}
 \left.\frac{D_{\rm tot}^{\,b+c}}{(b+c)!}\right|_{E_b\otimes E'_c}
 =(d_1\cdots d_b)\otimes(d'_1\cdots d'_c).
\end{equation}
The division is exact over the integers, even at primes dividing $(b+c)!$.
\end{prop}

\begin{proof}
Only the term with exponents $(b,c)$ in the binomial expansion can
reach the bottom summand. Its coefficient, including the successive
lowering factors, is $\binom{b+c}{b}b!c!=(b+c)!$.
The multinomial expansion gives the same assertion for any number
of chains.
\end{proof}

Equation \eqref{eq:divided} identifies the endpoint map. Even for
two one-step chains the tensor product can have a nonzero middle
graded piece, which a one-step realization of the endpoint map omits.

\subsection{Kernel lengths and the determinantal divisor}

Let the endpoint matrix $T$ have $n$ columns, rank $R>0$ and nonzero
Smith factors $s_i$. Write $v_i=v_p(s_i)$. Removing the contribution
of the free directions from the kernel length gives
\[
 k_t=\log_p|\ker(T\bmod p^t)|-t(n-R)=\sum_i\min(t,v_i),\qquad k_0=0.
\]
Then $k_t-k_{t-1}=\#\{i:v_i\ge t\}$ for $t\ge1$. In particular,
$2k_t-k_{t-1}-k_{t+1}$ counts the factors of valuation exactly $t$,
and $R-k_1$ counts the units. Unimodular row and column operations
preserve the ideal generated by the minors of any given size.
In Smith form $d_R=\prod_i|s_i|$. Hence, for a flattening as in
Theorem~\ref{th:height},
\begin{equation}\label{eq:kernel}
 v_p(c)=\lim_{t\to\infty} k_t-(R-a)v_p(g).
\end{equation}
The limit stabilizes at $t=\max_i v_i$. The pointed quotient
supplies $g$ and the chain supplies the first term of
\eqref{eq:kernel}. The real distance $D$ remains a separate input.

\subsection{The exact cost at finite powers}\label{sec:cost}

For two sites one unit apart, OpenAI \cite{ATG} gives the geometric
value $\log R$, the following matrix price and its derivative at zero.
At price $\lambda>0$ put $x=p^{-\lambda}$. The local loss is $\log R-\log Z_{T,p}(x)$, where
\[
 Z_{T,p}(x)=\sum_{i=1}^R x^{v_i}
   =R-(1-x)\sum_{t\ge1}(k_t-k_{t-1})x^{t-1}.
\]
The right derivative of the loss at $\lambda=0$ is
$(\log p)v_p(d_R)/R$. Summing these derivatives over the finitely
many contributing primes gives the first two terms of
\eqref{eq:height} exactly.

The next proof recovers the known price directly from a rank
test at each valuation, without a limit in the tensor power.

\begin{thm}\label{th:cost}
Let $\|\cdot\|_{p,\max}$ be the maximum of the $p$-adic absolute
values of the entries, normalized by $|p|_p=p^{-1}$. For every
integer $m\ge1$,
\begin{equation}\label{eq:cost}
 \inf_{T^{\otimes m}=\sum_jY_j}
 \sum_j \rk(Y_j)\,\|Y_j\|_{p,\max}^{\lambda}
 = Z_{T,p}(p^{-\lambda})^m ,
\end{equation}
where the infimum runs over finite decompositions into nonzero
rational matrices.
\end{thm}

\begin{proof}
First take $m=1$. Integral unimodular basis changes are $p$-adic
isometries. Decomposing the Smith form into its individual diagonal
entries gives the upper bound. For $t\in\Z$, let $B_t$ be the sum
of the terms with norm at least $p^{-t}$. Every entry of $T-B_t$
lies in $p^{t+1}\Z_p$. In Smith coordinates take the submatrix of
$B_t$ on the indices with $v_i\le t$. On dividing its rows by the
corresponding $s_i$ we obtain the identity modulo $p$. Thus
\[
 \#\{i:v_i\le t\}\le\rk B_t
 \le\sum_{\|Y_j\|_{p,\max}\ge p^{-t}}\rk Y_j .
\]
Multiply by $(1-x)x^t$ and sum over all integers $t$. A term with
norm $p^{-v}$ contributes the weight $x^v$, including when $v<0$.
This proves the lower bound with arbitrary denominators. The local
diagonal valuations of a tensor product are the pairwise sums of
the valuations of its factors. Hence $Z$ is multiplicative, and
applying the single-matrix result to $T^{\otimes m}$ proves the claim.
\end{proof}

For instance, $T=\diag(2,2,12)$ has $(k_0,k_1,k_2,k_3)=(0,3,4,4)$
at $p=2$. At price one the cost is $5/4$, and the minimum for the
tensor square is $25/16$.

\paragraph{The metric for the least slope.}
Use the enlarged spectral flag of \cite[Proposition~15.1]{LB}
with evaluation $\log\rk$, width one, $f$ entries in $T$,
$m_n=n f^n$ and at most $\max(2,n^2)$ summands in the flag
construction. The frame at stage $i$ has length
$\exp(m_n a_i^{\rm cut})$ for its cut endpoint $a_i^{\rm cut}$.
Give the finite places weight zero except for $\lambda\log p$ at $p$.
Taking logarithms in \eqref{eq:cost} and applying that proposition gives
\[
 -\lim_{n\to\infty}\frac{\mu_{\min}^{p,\lambda}(M_n^{\rm cost})}{m_n}
   =\log Z_{T,p}(p^{-\lambda}).
\]
The metric here uses cut endpoints. The degree in \eqref{eq:degree}
uses the Euclidean quotient metric. Only the limit of the normalized
least slopes is identified by this argument.

\section{What independent flattenings lose}\label{sec:compression}

The asymptotic subrank of the $W$ tensor is known
\cite[Lemma~6.3]{CGZ}. We use the elementary upper bound to test
what happens if each flattening has its own basis. Retain only the isomorphism class of each chain, allowing
an independent change of basis on each grouped space. To measure
the resulting loss, let $Q(Z)$ be the largest $r$ for which rational
linear maps acting separately at the three sites send $Z$ to
$\sum_{j=1}^r e_j\otimes e_j\otimes e_j$.

\begin{prop}\label{prop:slices}
In three copies of $\Q^2$ with basis indexed by $0,1$, write
$e_{ijk}=e_i\otimes e_j\otimes e_k$ and set
\[
 A=e_{000}+e_{111},\qquad B=e_{100}+e_{010}+e_{001}.
\]
For every $m\ge1$ the corresponding one-site flattenings of the
tensor powers give pairwise isomorphic integral chains. Nevertheless
\[
 Q(A^{\otimes m})=2^m,\qquad
 Q(B^{\otimes m})\le 3\sum_{k\le m/3}\binom mk
 \le 3\exp\{m\hb(1/3)\}.
\]
Taking $m$th roots separates the two sequences since
$\hb(1/3)<\log 2$.
\end{prop}

\begin{proof}
Every one-site flattening of $A$ or $B$ is a $2\times4$ matrix with
a minor of size two equal to $\pm1$. Both Smith factors are units.
Tensoring the integral changes of basis proves the chain assertion.

A slice is a vector at one site tensored with a matrix on the other
two. Local linear maps preserve this form. Suppose a diagonal tensor
of length $r$ is the sum of $a,b,c$ slices in the three directions.
If $a<r$, choose a functional annihilating the $a$ first-site vectors
and having at least $r-a$ nonzero coordinates. The homogeneous system
has at least $r-a$ free coordinates, which we may all set to one.
Contraction gives a diagonal matrix of rank at least $r-a$ and at
most $b+c$. Thus $r\le a+b+c$, also trivially true if $a\ge r$.

Each term in the support of $B^{\otimes m}$ consists of three binary
strings of total weight $m$. Assign it to the first site of weight
at most $m/3$, then group the terms by the string at that site. Each
group gives one slice. The binomial bound follows by weighting with
$2^{-k}\ge2^{-m/3}$ for $k\le m/3$ and summing $(1+1/2)^m$.
For $A$ the binary strings themselves index a diagonal of the full
dimension.
\end{proof}

Allowing a different basis at each cut loses the compatibility
between sites. With fixed bases even one matrix records every entry.

\section{A quotient line for Gaussian prime angles}\label{sec:gaussian}

Let $\lambda_4((z))=z^4/|z|^4$ over $\Q(\mathrm i)$. This Hecke
character has finite conductor $(1)$ and infinity type $4$. Its
$L$-function is entire. For $X=2^j$, $j\ge1$, put $H=4X$. For each
split rational prime $X<p<4X$ choose $p=|z_p|^2$. Define
\[
 c_p=j\min\{2(p-X),4X-p\}\Re z_p^4,\qquad
 S_i=\sum_p c_pp^i,\qquad c_0=-S_0.
\]
The choice of associate and conjugate leaves $c_p$ unchanged. With
discrete convolution on $\Z$, let
$T_H=\mathbf1_{[0,H)}*\mathbf1_{[0,H)}$ and form the integral vector
\[
 b(l)=\sum_p c_p\big(T_H(l-p)-T_H(l)\big),\qquad 0\le l<3H .
\]

\subsection{The balancing mass and both moments}

For $C(d)=\sum_lT_H(l)T_H(l-d)$, summing the two arithmetic
progressions in the triangular kernel gives, for $0\le d\le H$,
\[
 C(d)=\frac{2H^3+H}{3}-Hd^2+\frac{d^3-d}{2}.
\]
Equivalently, the second central difference is $3d-2H$ for
$1\le d<H$, with $C(0)=(2H^3+H)/3$ and $C(1)=C(0)-H$.
In $\sum_{r,s\ge0}c_rc_s C(|r-s|)$ the mass at zero cancels the
constant term and leaves $2HS_1^2$ from the quadratic term.
Pairs with exactly one zero endpoint contribute $-S_0(S_3-S_1)$
from the cubic and linear terms. We recover the full expression
of \cite[Section~7, equation~(11)]{W}:
\begin{equation}\label{eq:gauss}
 \mathcal U=\|b\|^2=2HS_1^2-S_0(S_3-S_1)
 +\sum_{p>r>0}c_pc_r\big((p-r)^3-(p-r)\big).
\end{equation}

Put $w=(1,b)^{\mathsf t}$ and mark the quotient
$\Z^{1+3H}/(w^\perp\cap\Z^{1+3H})$ by the image of $e_0$.
The map $x\mapsto w^{\mathsf t}x$ is onto, so $g=1$. The shortest
real lift of $1$ is $w/\|w\|^2$, giving
$\alpha=\tfrac12\log(1+\mathcal U)$ by \eqref{eq:degree}.
This construction uses the full time vector and requires no
estimate for the error of a projection.

For a lattice the slope is its degree divided by its rank.
Here we use the slopes of Le Blanc's pointed extension, with the
local degree terms of \cite[Theorem~15.2]{LB}. Apply that theorem
to the line just constructed to form $P$
with the single prime $3$, orthogonal column of length $3e^{-c}$
and $c=\tfrac12\log(1+X^{32/3})$. Here $c$ specifies a metric,
independently of the integer in Theorem~\ref{th:height}.
For every $m\ge1$ the maximal slope defect is
\begin{equation}\label{eq:defect}
 \delta=\frac{\mu_{\max}(P^{\otimes m})}{m}-\mu(P)
 =\tfrac12\pos{\alpha-c}
 =\tfrac14\pos{\log\frac{1+\mathcal U}{1+X^{32/3}}}.
\end{equation}

\subsection{A unimodular lift with a strict gap}\label{sec:lift}

Let $d=1+3H$ and set
\[
 U=\begin{pmatrix}1&0\\-b&I_{d-1}\end{pmatrix},\qquad
 L_w=\{B\in\operatorname{Mat}_d(\Q):Bw=0\}.
\]
The map $B\mapsto Bw$ has the integral section $v\mapsto ve_0^{\mathsf t}$.
Since $Uw=e_0$, the content is one. Rowwise orthogonal projection
gives the shortest real lift $e_0w^{\mathsf t}/\|w\|^2$. The line
spanned by $e_0$ in the image therefore has exactly the preceding
quotient metric.

The matrix $U$ is unimodular. Its local loss vanishes at every prime,
yet its rank is $d$ and the maximum rank in $L_w$ is $d-1$.
Logarithmic rank gives the strict gap $\log(d/(d-1))$. With
$y=\|w\|^2\ge1$, the data of Theorem~\ref{th:height} are
\[
 R=d,\qquad a=d-1,\qquad d_R=g=1,\qquad
 \|U\|_F^2=d-1+y,\qquad 1-z=\frac1{y(d-1+y)}.
\]
For $y>1$ we have $z>(d-1)/d$. Substitution into \eqref{eq:height}
and exponentiation give
\begin{equation}\label{eq:shear}
 1\le \frac1y\left(\frac{d-1+y-1/y}{d-1}\right)^{d-1}.
\end{equation}
Bernoulli's inequality bounds the right side below by
$(1+y-1/y)/y\ge1$. At $y=1$ we have equality. Thus every integral
vector $b$ passes this test. The first column already contains the
entire vector whose norm we seek to bound.

In dimension two, taking $b=(N)$ keeps the Smith factors at $1,1$
and the gap at $\log 2$, while the quotient degree
$\tfrac12\log(1+N^2)$ is unbounded. Replacing $U,w$ by
$U^{\otimes m},w^{\otimes m}$ and taking the space of matrices
annihilating the new vector reduces the gap to
$\log(d^m/(d^m-1))$. This operation changes the subspace.
In \eqref{eq:defect} the marked line is fixed before we take powers
of its extension.

\subsection{The Gaussian example and the limits of compression}\label{sec:zeros}

Let $\Theta_4$ be the supremum of the real parts of the nontrivial
zeros of $L(s,\lambda_4)$ over all heights. We state the analytic input separately. The
single-character estimates of \cite[Section~3]{A} use the energy
$\mathcal E=\mathcal U/(1024X^{10})$. If $\Theta_4\le\beta$ for
$1/2\le\beta<1$, then $\mathcal E\ll X^{2\beta-1}$.
For each fixed zero $\rho_0$ with real part $\beta_0>1/2$ one has
$\mathcal E\gg_{\rho_0}X^{2\beta_0-1}$ on every sufficiently large
dyadic scale. Applying these bounds to \eqref{eq:defect} and letting
$\beta_0$ approach the supremum when $\Theta_4>5/6$ gives
\begin{equation}\label{eq:limit}
 \lim_{j\to\infty}\frac{\delta}{\log X}
      =\tfrac12\pos{\Theta_4-5/6}.
\end{equation}
For the endpoint $\Theta_4=1$ the trivial bound $\mathcal E\ll X$
suffices for the upper estimate.
Indeed, the two energy exponents give $9+2\beta$ for $\mathcal U$.
Subtract $32/3$, take the positive part and divide by four as
in \eqref{eq:defect}. For example, at $\beta=13/15$ the resulting
upper bound on the limiting defect is $1/60$.

The limit cannot distinguish exponents below $5/6$.
\paragraph{External input for this example.} For comparison
with \cite{W}, the CM factorization of the fourth symmetric power of
$y^2=x^3-x$ and \href{https://github.com/openai/math/blob/25d68c071b4859f800ddbe07a3d51f37830104d2/preprints/The-Riemann-hypothesis-for-elliptic-curves-over-Q-and-their-symmetric-powers-December-19-2026/paper.pdf}{OpenAI, Theorem~1.3} give $\Theta_4=1/2$.
With this input $\mathcal U\ll X^{10}$ and the limit is zero. To see the factor involved, omit $2$ and use the unitary variable.
At a split prime the two outer eigenvalues of the fourth symmetric
power are the fourth powers of the normalized Gaussian generators.
At an inert prime the Hecke factor is $(1-p^{-2s})^{-1}$ and the full
inert polynomial is $(1-p^{-s})(1-p^{-2s})^2$. The other factors
are zeta and the Hecke function for the square of the normalized
CM character. They have no poles in the open critical strip, and
the omitted local factors have no zeros or poles there. This use
of the symmetric power theorem is separate from the height argument.

A separate question concerns product subspaces. If no flattening
satisfies $a_S/R_S\le\rho$, we have not determined whether minors
alone imply the strong relative height inequality. The common
choice of frames matters here. The rational basis changes used in
the proof of Proposition~\ref{prop:gap} need not preserve the
Euclidean distance used in Theorem~\ref{th:height}.

\clearpage
\section{How many coordinates do the congruences need?}\label{sec:graph}

In a table with one column for each prime $p$, let a plus sign
contribute $\log p$ to the row sum and a minus sign contribute
$-\log p$. Consider two rows.
\[
\begin{array}{c|rr}
 &3&5\\ \hline
 1&+&-\\
 2&-&+
\end{array}
\qquad
 Z_1=\log(3/5),\quad Z_2=\log(5/3).
\]
The two row sums cancel. In Section~\ref{sec:uniform} we will find an
integral lattice where the prescribed sublattice has degree zero
and the largest degree is $\log(5/3)$. We first determine how
small the lattice can be when we may permute rows.

The common space and its index in \eqref{eq:graph} specialize
Duchet-Annez's common-span theorem \cite[Theorem~4.3]{DA}.
Our question concerns what survives a coordinate projection.
Equation~\eqref{eq:project} counts the congruences it retains.
Theorem~\ref{th:marks} then optimizes the row permutations, and
Theorem~\ref{th:price} measures the loss from a uniform degree bound.

\subsection{A common rational space}

Fix a nonempty finite set of primes, depths $a_p\ge1$, and signs
$\sigma_{ip}$ for $1\le i\le n$. Put $P_p=p^{a_p}$,
$Q=\prod_pP_p$ and $S=\log Q$. Each row has two labels, called
colours. Each prime matches the left labels to the right labels by
\[
 E=\{1,\ldots,n\}\times\{+1,-1\},\qquad
 A_p(i,e)=(\pi_p i,\sigma_{ip}e),
\]
where $\pi_p$ permutes rows. Use the same symbol for the matrix
acting on column vectors. Draw every matching. In each connected
component $C$, the left and right sets $C^-,C^+$ have the same
size $r_C$. Write $c$ for the number of components. Define
\[
 V=\{(x,y)\in\Q^E\oplus\Q^E:
       \textstyle\sum_{i\in C^-}x_i=\sum_{j\in C^+}y_j
       \text{ for every } C\},\qquad
 \Lambda=V\cap\Z^{4n}.
\]
The lattice recording all local matchings is
\[
  L=\{(x,y)\in\Lambda:y\equiv A_px\bmod P_p\ \forall p\}.
\]

\begin{prop}\label{prop:graph}
The graphs $y=A_px$ span $V$, every integral input $x$ occurs in
$L$, and
\begin{equation}\label{eq:graph}
 \dim V=4n-c,\qquad [\Lambda:L]=Q^{2n-c}.
\end{equation}
Let $T$ retain left coordinates $I$ and right coordinates $J$.
Write $h_p=|A_p I\cap J|$ and let $f$ count components retained in full.
Then
\begin{equation}\label{eq:project}
 \rk T\Lambda=|I|+|J|-f,\qquad
 [T\Lambda:TL]=\prod_pP_p^{h_p-f}.
\end{equation}
\end{prop}

\begin{proof}
A linear form vanishes on all graphs precisely when its coefficients
at the ends of each edge sum to zero. The component equations thus
give a basis of the annihilator. Fix $p_0$. For given $x$, the
variable $y-A_{p_0}x$ ranges in the integral lattice with sum zero
on each right component. Its rank is $2n-c$. Prescribing its residue
at every prime is possible by the Chinese remainder theorem and
gives \eqref{eq:graph}.

A missing coordinate can absorb a component equation. Thus
$T\Lambda$ has just $f$ equations. On each fully retained
component the integral differences along the matching range over
all vectors of sum zero, by taking the left entries zero. Modulo $P_p$,
each edge with both ends retained imposes one equality. These are
independent except for one redundancy per fully retained component,
where the differences sum to zero. For a partial component, fill
the missing ends along the matching at each prime, combine by
Chinese remaindering and correct one missing entry by a multiple
of $Q$ to restore the exact sum. This proves \eqref{eq:project}.
\end{proof}

The fixed space matters. Suppose that all depths tend to infinity
with the matchings fixed. Allow the input image modulo $P_p$ to
have index $p^{\delta_p}$, with $\delta_p=o(a_p)$. It contains
$p^{\delta_p}$ times each basis vector. Divide corresponding lifts
by $p^{\delta_p}$. They converge $p$-adically to the graph basis
at $p$. Every rational linear equation common to the lifts therefore
vanishes on the graph. This proves minimality of $V$ for a fixed
rational space. The index in \eqref{eq:graph} is minimal inside
$\Lambda$ since every admissible lattice there lies in $L$.

\subsection{Choosing the row permutations}

Can we relabel the colours once on each side so that every edge
preserves its new colour? This asks for signs $\alpha_i,\gamma_j$
with
\[
                  \gamma_{\pi_p i}=\alpha_i\sigma_{ip}.
\]
For fixed permutations this is the classical balance criterion
of Harary \cite{Harary} on the bipartite graph of rows. The product
of signs around every cycle, including two parallel edges, must be
positive. Conversely, transport a root sign along paths. The cycle
condition makes the result independent of the path. The idea of moving the marks comes from
\cite[Section~3]{Goel}. Here the cancellation takes place in
$\{\pm1\}$ and requires no algebraicity assumption.

\begin{thm}\label{th:marks}
Call a nonempty set of rows $B$ admissible if one can choose signs
$\alpha_i$ so that $\sum_{i\in B}\alpha_i\sigma_{ip}$ is independent
of $p$. A relabelling exists for some permutations precisely when
the rows admit a partition into admissible sets. If $k_*$ is the
largest possible number of parts, the minimum dimension and index
under this requirement are attained together and equal
\begin{equation}\label{eq:marks}
                 4n-2k_*,\qquad Q^{2n-2k_*}.
\end{equation}
If each row takes both signs, the dimension is at least $3n$ even
without relabelling. With relabelling, equality holds exactly when
every row pattern up to overall sign has even multiplicity.
\end{thm}

\begin{proof}
Forget the colours. Each component of the row graph has equally many
left and right rows. The sum in the definition then equals the sum
of the right marks in that component. Restoring the colours splits
each component into exactly two connected copies, one per new colour.
Thus $c\le2k_*$. Conversely, on the right of each part take signs
with the prescribed sum. At each prime match equal values of
$\alpha_i\sigma_{ip}$ and $\gamma_j$. A disconnected part would
refine the partition into more admissible sets. Now use
\eqref{eq:graph}.

When every row changes sign, every component contains both right
colours. Hence $r_C\ge2$ and $c\le n$. No singleton is admissible.
Two rows form an admissible pair exactly when their patterns agree
up to sign, since a constant sum of magnitude two would force
constant rows.
\end{proof}

For example, the four rows $(--++),(-+-+),(+++-),(+---)$ have
zero column sums but no admissible pair. Their minimum dimension
with marks is $14$, compared with $12$ without marks. For any
table of changing rows one may instead duplicate each row with
half its weight. Label the copies by $r=\pm1$ and take
\[
           \pi_p(i,r)=(i,\sigma_{ip}r),\qquad
           \alpha_{i,r}=\gamma_{i,r}=r.
\]
The colour $re$ is preserved along every path. With $n$ now counting
copies, this realizes dimension $3n$ and index $Q^n$. The original
colour is still $e$, and the projection below uses that colour.

\section{What a uniform degree bound costs}\label{sec:uniform}

Use the standard Euclidean metric. In each component remove the
direction constant on both sides by orthogonal projection $P$.
Set $\ell=2n-c$ and
\[
 \mathcal L=Q^{-1/2}PL,\qquad
 \deg F=-\log\operatorname{covol} F,\qquad
 \Delta=\max_{F\subseteq\mathcal L}\deg F .
\]
Volumes are taken in the real span of each sublattice. The zero
lattice has degree zero. Discreteness of the exterior powers gives
the maximum. Both $\Lambda$ and the lattice of removed constants
have covolume $\prod_C\sqrt{2r_C}$. Indeed each primitive equation
has normal of that length in its component, and the integral
constants lie in $L$. Dividing covolumes and using \eqref{eq:graph}
shows that $\mathcal L$ has rank $2\ell$ and covolume one.

Retain all negative right labels $J$, and one left label per row
in $I$. Assume each component has both right colours. Let $l_C,b_C$
count the omitted left and right coordinates in $C$, respectively.
Write $F_I=Q^{-1/2}P(L\cap\ker T)$ and $Z_i=\sum_p\sigma_{ip}\log P_p$.

\begin{thm}\label{th:price}
The weight of the edges with both ends retained is
\begin{equation}\label{eq:volume}
 \sum_p h_p\log P_p=\ell S/2+\deg F_I+G_I,\qquad
 G_I=\frac12\sum_C\log\left(l_C+b_C-\frac{2l_C b_C}{r_C}\right).
\end{equation}
In particular $0\le G_I\le(n-c)\log 2$. For the choice $I_+$ of
all positive left labels the weight is $(nS-\sum_i Z_i)/2$.
A common upper bound for the degrees must satisfy
\begin{equation}\label{eq:uniform}
 \ell S/2+\Delta\ \ge\
 \frac{nS}2+\frac12\sum_i|Z_i|-(n-c)\log 2.
\end{equation}
When $c=n$ equality holds in \eqref{eq:uniform}, and
$\deg F_{I_+}=-\frac12\sum_i Z_i$.
\end{thm}

\begin{proof}
Put $K_0=\Lambda\cap\ker T$ and $K=L\cap\ker T$. No component
is fully retained. By \eqref{eq:graph} and \eqref{eq:project},
$\rk K_0=\ell$ and $[K_0:K]=Q^\ell\prod_pP_p^{-h_p}$.
Each component has a retained coordinate, so $P$ is injective
on the real span of $K_0$. Taking volumes gives \eqref{eq:volume}
with $G_I=\log\operatorname{covol}PK_0$.

In one component suppress subscripts and set $u=l+b$. On the
omitted coordinates the primitive equation has normal
$(\mathbf1_l,-\mathbf1_b)$, so the squared covolume is $u$.
The squared length of the projection of the constant vector onto
this kernel is $u-(l-b)^2/u=4lb/u$. Projecting away the constant
therefore multiplies squared volume by $1-4lb/(2ru)$, by the
rank-one determinant formula. This gives the displayed expression
for $G_I$. As $l$ varies from $0$ to $r$, the factor interpolates
between $b$ and $r-b$. Both lie in $[1,r-1]$. Use
$r-1\le2^{r-2}$ and $\sum_C r_C=2n$.

Each left row contributes either $(S-Z_i)/2$ or $(S+Z_i)/2$.
Choosing the larger in every row proves \eqref{eq:uniform}.
This choice tests the uniform bound. The prescribed cut keeps
the first option even when it is smaller.

If $c=n$, every $r_C=2$. Order the two labels on each side.
Write $A$ and $B$ for the products of $P_p$ at the identity and
the swap, respectively. The solutions in that component are
\[
 (x_1,x_2,y_1,y_2)=(z,z+u-v,z+u,z-v),
 \quad z\in\Z,\quad u\in A\Z,\quad v\in B\Z .
\]
After projection the two parameter directions are orthonormal.
Scaling gives orthogonal axes of lengths $A/\sqrt Q$ and
$B/\sqrt Q$. The short axes together attain $\Delta$. Indeed
any nonzero exterior product has a nonzero integral minor in the
axis basis, and the corresponding product of lengths is at least
the product of all lengths below one. Thus each component contributes
$\tfrac12|\log(A/B)|$. Both left labels there have
$|Z_i|=|\log(A/B)|$, since the right colours are opposite.
Each row occurs twice among all left labels. Summing first over
labels counts each component twice, so
$\Delta=\tfrac12\sum_i|Z_i|$. Also $G_I=0$ when all $r_C=2$.
This proves both assertions at $c=n$.
\end{proof}

In the opening table take $\pi_3$ to be the identity and $\pi_5$
the swap. Left marks $(+,+)$ and right marks $(+,-)$ work.
The two components each have size two on each side. The degree of
the prescribed kernel is zero and $\Delta=\log(5/3)$, as claimed.
In general at $c=n$ the exact loss $\Delta-\deg F_{I_+}$ is
$\sum_i\max(Z_i,0)$. Even cancelling all marks leaves this loss
if we use a bound for every sublattice.

\section{Four points and a short prime sum}\label{sec:points}

We now obtain the same absolute value from polynomial evaluation.
The construction treats two complementary colours at a time.
It does not give a single family of restrictions for arbitrary
subsets of an angle space as in the setting of \cite[Section~2]{Bands}.

\subsection{One row at a time}

The index formula below is a homogeneous integral version of the
confluent Vandermonde determinant \cite[Section~4.4]{VW}.
We need the volume comparison as well. It tells us whether the
cost falls if we allow polynomials of larger degree.

Take a single row and put $A=\prod_{\sigma_p=+1}P_p$ and
$B=\prod_{\sigma_p=-1}P_p$. The following primitive vectors
represent four distinct points of the projective line.
\[
      P_+=(1,0),\quad P_-=(0,1),\quad
      Q_+=(B,A),\quad Q_-=(-A,B).
\]
The absolute cross determinants are $A$ for equal colours and
$B$ for opposite colours. The determinant $A^2+B^2$ between the
two right points is coprime to $Q=AB$.

\begin{prop}\label{prop:points}
On integral binary forms of degree $W-1$, at each point $z_i$
retain the first $k_i\ge0$ coefficients of $F(z_i+Tz_i')$, where
$\det(z_i,z_i')=1$. For $k=\sum_i k_i$ the joint kernel has rank
$(W-k)_+$. If $W\ge k$ the image has index
\begin{equation}\label{eq:points}
             \prod_{i<j}|\det(z_i,z_j)|^{k_i k_j}
             \quad\text{in }\Z^k.
\end{equation}
For the pair $P_+,Q_-$ of lengths $r,s$ with $W\ge r+s$, give
the monomials the orthonormal metric. The sum of the logarithms
of the two individual row volumes (the norms of the exterior
products of their rows), less the logarithmic covolume
of the joint kernel, is
\begin{equation}\label{eq:pointcost}
             rs\log\sqrt{A^2+B^2}+O(W^2).
\end{equation}
The implied constant is independent of the primes and depths.
\end{prop}

\begin{proof}
In coordinates with basis $(z_i,z_i')$, vanishing is divisibility
by $\det(z_i,(X,Y))^{k_i}$. By primitivity and Gauss's lemma the
joint kernel consists of multiples of the product of these powers.
This gives the rank. Add points successively. On the old kernel the
previous product acts on the next coefficient list by a triangular
matrix with its value at the new point on the diagonal. The remaining
degree allows every new list by unimodular coordinates. Multiplying
indices proves \eqref{eq:points}.

For one list of length $s$ at $z$, adding a real multiple of $z$
to $z'$ changes rows by a unit triangular matrix. Make $z'$
perpendicular to $z$. Its length is now $\|z\|^{-1}$. The row
scalings in rotated coordinates are $\|z\|^{W-1-2j}$ for $0\le j<s$.
A rotation on degree $W-1$ forms and its inverse have norms at most
$\exp(O(W))$ by the binomial theorem. The log volume is therefore
$s(W-s)\log\|z\|+O(W^2)$.

For the kernel, multiply the remaining monomials by the product
of linear factors above. Rotate the factor at $Q_-$ to a coordinate
axis. In the rotated basis its $s$th power shifts coefficients and
scales them by $\|Q_-\|^s$. The two changes of basis cost at most
$\exp(O(W))$ in either direction. Multiplying last by the factor
at $P_+$ just shifts coefficients in the original basis. Each
singular value of this multiplication map is thus
$\|Q_-\|^s\exp(O(W))$. Subtracting the log volume of its $W-r-s$
columns proves \eqref{eq:pointcost}.
\end{proof}

For fixed $r,s,W$ replace each depth by $D a_p$ and divide
\eqref{eq:pointcost} by $Drs$ for $r,s>0$. The limit as $D\to\infty$
is $\max(\log A,\log B)=(S+|Z|)/2$, where $Z=\log(A/B)$ uses
the original depths. The pair's log index on this scale is
$\log B=(S-Z)/2$. Extra width has disappeared from the difference.
Even moving all four points, keeping them distinct and preserving
the required divisibilities, cannot lower the limiting average
of the two opposite pair costs at $W=r+s$. Indeed each equal-colour determinant is a nonzero
multiple of $A^D$, and each opposite-colour determinant is a
nonzero multiple of $B^D$. Hadamard bounds each determinant in
absolute value by the product of the two lengths. Summing the two log inequalities
for each matching bounds half the sum of the four log lengths
below by both $D\log A$ and $D\log B$. This argument requires
charging both pairs.

\subsection{Choosing signs with given probabilities}

The following estimate keeps the exact one-prime probabilities.
It uses systematic sampling \cite{Madow}.

\begin{prop}\label{prop:round}
Let $w_j>0$, $M=\max w_j$, and prescribe the probabilities $q_j$
that signs $\sigma_j$ are positive. Write $Z=\sum_j w_j\sigma_j$
and $\mu=\sum_jw_j(2q_j-1)$. There is a joint distribution with
\begin{equation}\label{eq:round}
 |Z-\mu|\le 2M,\qquad
 0\le\mathbf E|Z|-|\mu|\le M .
\end{equation}
The constant in the expectation bound is best possible.
\end{prop}

\begin{proof}
Order the weights decreasingly. Set $s_j=\sum_{i\le j}q_i$,
$s_0=0$, and take one uniform $v\in[0,1)$. The positive indicator
is $\lfloor s_j+v\rfloor-\lfloor s_{j-1}+v\rfloor$. Its mean is
$q_j$. The number of positives in a prefix is $\lfloor s_j+v\rfloor$.
Each prefix count is increasing in $v$ and varies by at most one.
Summation by parts with weights $w_j-w_{j+1}$, ending with
$w_{m+1}=0$ for $m$ terms, shows that $Z$ ranges over an interval
of length at most $2M$. Hence its variance is at most $M^2$, by
comparison with the midpoint. Jensen's inequality and
$\mathbf E|Z-\mu|\le\sqrt{\operatorname{Var}Z}$ prove the result.
One fair sign gives equality.
\end{proof}

\section{An arithmetic test for the loss}\label{sec:window}

Let $K=\Q(\sqrt2)$, $\tau=\pi/\log(1+\sqrt2)$ and
$\xi((\alpha))=|\alpha/\bar\alpha|^{i\tau}$. The field has class
number one and the fundamental unit contributes phase $2\pi$.
Thus $\xi$ is well defined and unramified at finite places.
Its real parameters $\tau,-\tau$ are distinct, so it is not a norm
twist of the trivial character and its Hecke $L$-function has no
pole. Their difference also rules out the algebraic parameters of
\cite[Theorem~1.1]{Alg} after any common norm twist.

Fix $0<h<\tfrac12\log 3$. For $d\ge h$ and $0<t<h$ take
\[
 I_t=\{(p,j):p\text{ odd prime},\ j\ge1,\ d<t+j\log p<d+h\}.
\]
A prime occurs at most once even in the union over $t$, since
$2h<\log 3$. At a split prime let $\beta_{pj}=\Re(\xi(\mathfrak p)^j)$
for either prime over $p$. At an inert prime put
$\beta_{pj}=\mathbf1_{2\mid j}$. Define
\[
 U(t)=\sum_{I_t}\log p,\quad V(t)=\sum_{I_t}\beta_{pj}\log p,
 \quad (W_0,W_1)=\int_0^h e^t(U(t),V(t))\,dt,\qquad b=e^{-d/2}.
\]

\subsection{What the sampling must preserve}

Draw $x$ from Haar probability on $O(2)$ and $u$ uniformly on
$[0,1]$, independently. The left sign $L_0$ is positive if
$u< f(x)=1/2+x_{11}/4$. At a split prime take $g_p$ to be the
rotation with phase $\xi(\mathfrak p)$ or its inverse with equal
probabilities. At an inert prime use a uniform reflection.
The right sign $H_p$ is positive if $v_p<f(xg_p^j)$, with $v_p$
uniform and independent of $g_p$ at that prime. These one-prime
laws are conditional on $t,x,u$. Dependence across primes is free.
Set $\sigma_p=L_0 H_p$ and $Z=\sum_{I_t}\sigma_p\log p$. Since
$\mathbf E g_p^j=\beta_{pj}\mathrm{Id}$ and
$\mathbf E x_{11}^2=1/2$, we have
\begin{equation}\label{eq:means}
 \mathbf E(Z\mid t,x,u)=L_0 x_{11}V(t)/2,\qquad
 \mathbf E(Z\mid t)=V(t)/8.
\end{equation}
Indeed $\mathbf E(L_0\mid x)=x_{11}/2$, so the second mean
follows by averaging the first. Each row includes the pair
$(L_0,H_p)$ and its simultaneous sign reversal. The positive
left label hits the negative right label precisely for $\sigma_p=-1$.
With weight $be^t/2$ the prescribed hit count per row and per
unit depth therefore integrates to
\[
       \mathcal R_-=\frac b4 W_0-\frac b{32} W_1.
\]
Using the other right colour reverses the sign of $W_1$.

Their average $bW_0/4$ is the scalar term.
Let $\mathcal C(d)$ be the infimum over the above joint laws of
\[
 \frac b4\int_0^h e^t\big(U(t)+\mathbf E(|Z|\mid t)\big)\,dt .
\]
By \eqref{eq:pointcost} this is the least limiting four-point
cost at common depth $D$ with the same weight $be^t/2$.
For empty windows take all costs to be zero.

The infimum lets us choose how to couple the signs. The absolute
value is taken separately at each window position. A bound on
$|W_1|$ alone would allow cancellation between positions. The next estimate quantifies the resulting cost.

\begin{thm}\label{th:window}
For $\mathcal J(d)=\int_0^h e^t|V(t)|\,dt$ we have
\begin{equation}\label{eq:loss}
 0\le \mathcal C(d)-\frac b4 W_0-\frac b{4\pi}\mathcal J(d)
 \le \frac b4(e^h-1)(d+h).
\end{equation}
For all sufficiently large $d$, the same infimum is obtained from the lattices in Section~\ref{sec:uniform}. For these
lattices set $a_p=D$ and integrate $(\ell S/2+\Delta)/(nD)$ with
weight $be^t/2$, taking the depth limit before the row limit.
Here the components must contain both right colours, row permutations
may depend on $t$, and the empirical row laws approach the allowed
sign laws. This infimum is unchanged by requiring marks.

For $1/2\le B<1$ we have the equivalence
\begin{equation}\label{eq:zeros}
 \mathcal C(d)-bW_0/4=O_{h,\xi}(e^{(B-1/2)d})
 \quad\Longleftrightarrow\quad
 L_K(s,\xi)\ne0\quad(\Re s>B).
\end{equation}
\end{thm}

\begin{proof}
By \eqref{eq:means} and $\mathbf E|x_{11}|=2/\pi$, conditional
Jensen gives $\mathbf E(|Z|\mid t)\ge |V(t)|/\pi$.
Apply Proposition~\ref{prop:round} conditionally on $t,x,u$ to
the signs, with weights $\log p\le d+h$. To recover the full
one-prime law after choosing the signs, sample $(g_p,v_p)$ from
its original distribution conditional on the chosen sign at that
prime. Both outcomes have positive probability because $1/4\le f\le3/4$. This proves
\eqref{eq:loss}. The construction preserves each local distribution.
The auxiliary variable $v_p$ may vary with $p$.

For fixed $d$ there are finitely many windows and sign patterns.
Use the same conditional law on each interval of constant $I_t$,
averaging over that interval with weight $e^t$ if needed.
Approximate the resulting probabilities of the finitely many sign patterns
by rational frequencies on their support. These are the frequencies
after averaging in $x,u$. Only the limiting law must have the
prescribed conditional marginals. For each fixed table let $D\to\infty$,
then pass to the frequency limit. The error in
\eqref{eq:uniform} after division by $nD$ is at most $(\log 2)/D$.
This proves the lower bound for the infimum.

For the reverse bound, minimize the conditional expectation of
$|Z|$ among all laws on sign patterns with the required marginals.
Among minimizers choose one with least mass on constant patterns.
These choices can be made measurably by enumerating the finitely
many vertices of the set of feasible probabilities and
breaking ties in a fixed order. There are more than four primes
for all large $d$, uniformly in $t$, by the prime number theorem
on first powers. Each marginal lies in $[1/4,3/4]$. If the all-plus
pattern has positive mass, some pattern of positive mass has at
least two minus signs, since their expected number exceeds one.
Exchange one of those signs with the corresponding plus sign on
equal portions of the two masses. Both new weighted sums lie
between the original sums and have the same total. Convexity
ensures that the cost cannot increase. Both patterns are now
nonconstant, a contradiction. The all-minus case is identical.
Recover the local laws as above. Duplicating each row now gives
marks and $c=n$, attaining the lower bound in the limit.

\smallskip
\noindent\emph{Recovering the zeros.}
Suppose $\mathcal J(d)\ll e^{Bd}$. Put $F(s)=-L'_K(s,\xi)/(2L_K(s,\xi))$. Its Dirichlet series
away from $2$ has coefficients $\beta_{pj}\log p$ at $p^j$.
Indeed at inert primes the ideal norm is $p^2$ and $\xi((p))=1$.
Let $V_*(y)$ sum those coefficients over $y<j\log p<y+h$.
Thus $V(t)=V_*(d-t)$. Our hypothesis gives absolute
convergence of the following integral for $\Re s>B$ by covering
the half-line with intervals of length $h$. For $\Re s>1$,
\[
 \int_0^\infty e^{-sy}V_*(y)\,dy
       =\frac{e^{hs}-1}{s}\big(F(s)-F_2(s)\big),
\]
where $F_2$ is the Euler contribution at $2$, analytic for
$\Re s>0$. Here $\log 3>h$ removes the lower endpoint correction.
The multiplier has no zero for $\Re s>0$. A zero of multiplicity
$m$ to the right of $B$ would give $F$ a pole of residue $-m/2$,
contradicting analyticity of the integral.

\smallskip
\noindent\emph{Bounding the short sums.}
Conversely suppose all nontrivial zeros have real part at most
$B$. We give the mean square argument to retain the endpoint
$B=1/2$. Use the standard Hecke functional equation and local
zero count \cite[Chapter~5]{IK}. On $0<t<h$ the explicit formula
in distributions, with zeros counted with multiplicity, is
\[
 V(t)=-\frac12\sum_\rho e^{\rho d}\frac{e^{h\rho}-1}{\rho}
                       e^{-\rho t}+R_d(t),\qquad
 \|R_d\|_{L^2(0,h)}\ll_{h,\xi}1 .
\]
Indeed, test the inverse integral of
$F(s)e^{s(d-t)}(e^{hs}-1)/s$ against a smooth function supported
in $(0,h)$ and shift from $2$ to $-1/4$. In each unit height
interval there are $O_\xi(\log(2+|y|))$ zeros, so one may choose
horizontal edges at distance $\gg_\xi1/\log(2+|y|)$ from the
ordinates. The local partial fraction formula then gives
$F(s)=O_\xi(\log^2(2+|y|))$ there, and the test transform has rapid
decay. The two real gamma factors have shifts $\pm i\tau$, so only
the trivial zeros at $\pm i\tau$ are crossed. Their terms are
bounded. The window contains at most one power of $2$, also
with bounded weight. On the new line the functional equation
bounds the multiplier including $e^{sd}$ by
$O_{h,\xi}(e^{-d/4}\log(2+|y|)/(1+|y|))$, so Plancherel gives
the asserted remainder.

Group zeros with $k\le\Im\rho<k+1$. The sum of absolute coefficients
in group $k$ is $\ll_{h,\xi} e^{Bd}\log(2+|k|)/(1+|k|)$.
Multiply the exponentials by a smooth compactly supported function
equal to one on $[0,h]$. Two integrations by parts bound their
inner products across groups $k,l$ by $O_h((1+|k-l|)^{-2})$.
The group bounds are square summable and this last sequence is
summable. Cauchy--Schwarz at each group difference gives convergence
in $L^2$ and $\|V\|_2\ll_{h,\xi}e^{Bd}$. This bounds $\mathcal J$
and completes the proof by \eqref{eq:loss}.
\end{proof}

At $B=1/2$ a bounded excess over the exact scalar term $bW_0/4$
would therefore settle the Riemann hypothesis for this $\xi$.
For comparison, Liu \cite[Theorem~1.1]{Liu} gives the admissible
value $B=0.8475127441296088\ldots$ under the inputs listed there. In \eqref{eq:zeros}
this gives an excess $O_{h,\xi}(e^{0.347513d})$. Reaching
$B=5/6$ would require the smaller exponent $1/3$.
The calculation gives no new zero-free region. The possible gain
lies in estimating the prescribed degree in \eqref{eq:volume}
directly, before replacing it by $\Delta$.

\section{Can a sublattice mix many rows cheaply?}\label{sec:rows}

Section~\ref{sec:graph} asked how much information a projection can retain.
A coordinate projection makes its choices one row at a time.
A sublattice can instead contain graphs of maps between different
rows. We now allow such graphs. We show that in a family of ideal
lattices a sublattice of small covolume is close, in dimension, to
taking whole rows. Local conditions can force it to be far from
every such choice.

\subsection{Two copies joined at the prime above two}

Put $\rho=\sqrt2$, $K=\Q(\rho)$, $\mathcal O=\Z[\rho]$,
$\varepsilon=1+\rho$ and $L=\log\varepsilon$.
For a nonzero integral ideal $I=(\alpha)$ put
$u_I=\tfrac12\log|\alpha/\alpha'|\bmod L$, where a prime denotes
conjugation. We use that $\mathcal O$ is norm Euclidean. Indeed,
rounding both rational coefficients leaves absolute norm at most
$1/2$. For a real shift $s$ choose a generator with
$t=\tfrac12\log|\alpha/\alpha'|-s$ in $[-L/2,L/2)$.
Use the norm
\[
 |x|_{I,s}^2=\frac{e^{-2s}|x|^2+e^{2s}|x'|^2}{2\sqrt2\,NI}.
\]
One copy has covolume one but can contain a vector shorter than one.
Take instead
\[
 D_s(I)=\{(x,y)\in I^2:x-y\in\rho I\},\qquad
 \|(x,y)\|^2=2^{-1/2}(|x|_{I,s}^2+|y|_{I,s}^2).
\]
The index two compensates exactly for the change of metric.
All covolumes below are taken in the real span of the lattice.

\begin{prop}\label{prop:joined}
Every subgroup of $D_s(I)$ of rank one, two or three has covolume
at least $\sqrt{\cosh(2t)}$. The bound is attained in ranks one
and three. The full lattice has covolume one.
\end{prop}
\begin{proof}
Put $C=\cosh(2t)$ and $S=\sinh(2t)$. The four vectors
$\alpha(1,1),\alpha(-1,1),\alpha(\rho,0),\alpha(0,\rho)$ form
a basis since the constant coefficients must have the same parity.
Their Gram matrix is
\[
 G_t=\begin{pmatrix} C\,1_2&S U\\S U^{\mathsf t}&C\,1_2\end{pmatrix},
 \qquad U=2^{-1/2}\begin{pmatrix}1&1\\-1&1\end{pmatrix}.
\]
Its inverse is $G_{-t}$, integrally isometric to $G_t$ by changing
two signs. Its least eigenvalue is at least $\sqrt2-1$.
The coordinate vectors have squared length $C\le\sqrt2$. All
other nonzero vectors have squared length at least $\sqrt2$.
For ordinary coordinate square sum at least four this follows from
the eigenvalue bound. For sums two and three the bounds are
$2C-\sqrt2|S|$ and $3C-2\sqrt2|S|$, respectively. Both decrease
to $\sqrt2$ as $|2t|$ increases to $L$. This proves the line
assertion and, by primitive dual normals, its rank-three counterpart.

If a plane lattice had area $A<\sqrt C$, take a shortest vector
$v$ and reduce a basis partner $w$ by multiples of $v$. Writing
$b=\|v\|^2$ gives $|\langle v,w\rangle|\le b/2$ and
\[
 C\le b\le 2A/\sqrt3<\sqrt2,\qquad
 \|w\|^2\le A^2/b+b/4<1+\sqrt2/4<\sqrt2.
\]
Both are signed coordinate vectors. Their squared area is at least
$C^2-S^2/2=(1+C^2)/2\ge C$, a contradiction.
\end{proof}

\paragraph{A local plane that records the angle.}
Let $P_s(I)$ be generated by the first two basis vectors above.
For every odd rational prime $p$, take images in $D_s(I)/pD_s(I)$,
identifying the underlying groups for different shifts. Then
\[
 \tfrac12\dim_{\mathbb F_p}
 (\overline{P_{s-L/4}(I)}\cap\overline{P_{s+L/4}(I)})
 ={\bf1}_{\{\dist(s-u_I,L\Z)<L/4\}}
\]
away from the endpoints. Indeed the two generators of $I$ agree up
to sign on this arc. Elsewhere they differ by a fundamental unit,
so the two pairs together have index two in the joined lattice.
This follows also by using $1,\varepsilon$ as the integral basis
in each copy and imposing one parity condition in each plane.
The first Fourier coefficient, with positive exponential, is
$e^{2\pi i u_I/L}/\pi$. At a single split branch both planes
surject onto the two coordinates, since $2$ is invertible there.
The joint reduction matters.

\subsection{The price of prescribing planes}

Let $c=\sqrt{3/2}$. Use one row for every ideal $I=vw$ with
$v,w$ prime ideals of norms in $(T,cT]$, allowing equality and
counting unordered pairs once. Denote their number by $N$.
Unique factorization and the prime number theorem in the two
split classes modulo eight give $N\asymp T^2/\log^2 T$. Set
$E=\bigoplus_I D_s(I)$ orthogonally, and write $E_F$ for the
sum on a subset $F$ of the rows. For subspaces use the distance
$d(U,V)=\dim U+\dim V-2\dim(U\cap V)$.

\begin{thm}\label{th:whole}
For any saturated integer sublattice $A\subset E$ put
$B=\log\operatorname{covol} A$. Then $B\ge0$ and some set $F$
satisfies
\[
 d(A_{\Q},E_{F,\Q})\ll T^{3/2}+B+(BT^4)^{1/3}.
\]
The same bound with the same $F$ holds after reduction modulo
every rational prime. The constant is independent of $s$ and $A$.
\end{thm}
\begin{proof}
Order the rows arbitrarily. Project onto the first, continue with
the kernel, and repeat. Write $k_i$ for each image rank and
$P=\{i:0<k_i<4\}$. In each step the projected volume is at most
the quotient volume, by orthogonal projection. Proposition~\ref{prop:joined}
therefore gives
\[
 B\ge\tfrac12\sum_{i\in P}\log\cosh(2t_i)
 \gg\sum_{i\in P}\dist(s-u_{I_i},L\Z)^2.
\]
We may set aside $O(T^{3/2})$ rows involving inert primes or
conjugate pairs. Indeed inert norms are squares, and each split
prime has just one conjugate. The other ideals have odd norm and
no rational integer divisor greater than one. Two distinct such
ideals have angular distance $d_0\gg T^{-2}$. To see this choose
generators $\alpha,\gamma$ with closest angles. Then
\[
 2\sqrt{NI\,NJ}\sinh d_0
 =\big||\alpha\gamma'|-|\alpha'\gamma|\big|.
\]
A nonzero right side is at least a constant by taking the trace
or the difference of conjugates. If it vanishes, $\alpha/\gamma$
is rational or $\rho$ times a rational. The second possibility
contradicts odd norms, and the first forces equality by primitivity.
The $j$th closest of the remaining angles is thus at distance
$\gg (j-1)/T^2$. Summing squares gives
$|P|\ll T^{3/2}+(BT^4)^{1/3}$.

This argument alone could miss a graph between two sets of rows.
For any orthogonal split $E=E_1\perp E_2$ into whole rows, write
$A_i=A\cap E_i$, $U_i=\operatorname{pr}_i A$ and
$k=\rk A-\rk A_1-\rk A_2$. Then
\[
 (\operatorname{covol}A)^2\ge
 2^k\prod_{i=1}^2\operatorname{covol}(A_i)
                        \operatorname{covol}(U_i)\ge2^k .
\]
Indeed $A/(A_1\oplus A_2)$ embeds in each $U_i/A_i$, which is
torsion free by saturation. Project lifts of a basis orthogonally
away from $A_i$ on each side. The two positive Gram matrices $G_i$
satisfy $\sqrt{\det G_i}=\operatorname{covol}(U_i)/
\operatorname{covol}(A_i)$. The joint matrix is $G_1+G_2$.
Apply $1+x\ge2\sqrt x$ to the eigenvalues of
$G_1^{-1/2}G_2G_1^{-1/2}$ and use the row estimate on all four lattices.
For $k=0$ use the empty product.

Take $F=\{i:k_i=4\}$ and put $F\cup P$ on the first side.
Projection there is injective by the row filtration. Thus the
second projection has rank $k\le2B/\log2$. Projection outside
$F$ has rank at most $4|P|+k$, while $\rk A\ge4|F|$.
This gives $d\le8|P|+2k$. Saturation preserves ranks upon
reduction, and the reduced intersection contains the reduction
of the integral intersection.
\end{proof}

\begin{cor}\label{cor:planes}
Partition the rows into groups $J_p$ indexed by distinct primes.
In each row prescribe any plane modulo its assigned prime. Suppose
$\rk A=2N+o(N)$ and the sum over $p$ of the ranks of the maps
from $A$ to the rows in $J_p$ modulo their planes and $p$ is $o(N)$.
Then $B\gg T^2/\log^6 T$.
\end{cor}
\begin{proof}
Projection onto $F$ has full rank by the triangular construction
of $F$. The row bound on its kernel gives
$[E_F:\operatorname{pr}_F A]\le e^B$.
If $a_p$ is the rank in the hypothesis, the projected image on
$F\cap J_p$ modulo $p$ has codimension at least
$2|F\cap J_p|-a_p$. Each missing dimension contributes a factor
$p$ to the index by elementary divisors. Hence
$B\ge(\log2)(2|F|-\sum_p a_p)$.
If $B$ were less than a sufficiently small constant times $N^3/T^4$,
Theorem~\ref{th:whole} would give $|F|\ge N/4$ for large $T$.
The index bound would then imply $B\gg N$, a contradiction.
\end{proof}

The cost is an absolute log covolume. The proof allows coupled rows
and different reduction primes. It does not apply to a signed difference
of two large heights or to a condition specifying only the dimension
of an intersection without prescribing the planes.

\subsection{A sharp order of magnitude using only fixed frequencies}

The previous bound used the closest possible pair of angles.
Prescribing a plane on almost every row is more demanding. It forces
a positive fraction of the rows to contribute, unless many dimensions
are lost in projection. Seven nonconstant Fourier modes suffice to tell
these cases apart.

\begin{thm}\label{th:linear}
Under the hypotheses of Corollary~\ref{cor:planes}, uniformly in the
shift and the assigned primes and planes,
\[
       B\gg N\asymp T^2/(\log T)^2.
\]
This order is attained for the planes obtained by reducing $P_s(I)$
itself, for every assignment of primes to rows.
\end{thm}
\begin{proof}
For $1\le j\le7$ let $\psi_j(I)=e^{2\pi i j u_I/L}$.
This is a fixed unramified Hecke character. Its two real
frequencies are nonzero and opposite, so it is not a power of the
norm. Equivalently, it is trivial on rational ideals and has
infinite order on $(3+\sqrt2)$, by the distinct valuations at
the two primes above seven. By the prime ideal theorem for fixed
Hecke characters \cite[Chapter~5]{IK}, with partial summation,
\[
 \sum_{T<Nv\le cT}\psi_j(v)=o(T/\log T).
\]
Hence $\sum_I\psi_j(I)=o(N)$ by squaring and adding the repeated
pairs once before dividing by two. The diagonal is $O(T/\log T)$.
Only these seven nonconstant modes and the constant are needed.

The nonnegative polynomial
$P(x)=|\sum_{j=0}^7e^{2\pi i j x}|^2/8$ has mean one and $P(0)=8$.
Fix $\eta>0$ small enough that $P(x)\ge6$ within $\eta$ of an
integer. Its sum at $(u_I-s)/L$ is $N+o(N)$ uniformly in $s$,
since translation only changes phases. Thus at most $N/5$ rows
are this close to the chosen center for large $T$.

In the filtration of Theorem~\ref{th:whole} the index argument
gives $2|F|\le B/\log2+o(N)$. Since $2N+o(N)\le4|F|+3|P_{\rm rows}|$,
where $P_{\rm rows}$ denotes the partial rows, either
$B\ge(\log2)N/4$ or there are at least $N/3$ partial rows.
In the latter case at least $2N/15$ pay at least
$\tfrac12\log\cosh(2\eta L)>0$ each.

For the matching example take the orthogonal sum of the first
two basis vectors in every row. This is saturated, has rank $2N$
and realizes the indicated planes exactly. Its log covolume is
$\sum_I\log\cosh(2t_I)\le N\log\sqrt2$.
\end{proof}

The absolute cost can therefore be linear even for a perfectly
compatible family of local planes. This conclusion alone places no
lower bound on a difference in which two such costs are subtracted.

\phantomsection

\end{document}